\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The ascending-descending order of a sequential jury is not always the best one}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{conjecture}{Conjecture}
\numberwithin{equation}{section}

\newcommand{\EE}{\mathrm E}
\newcommand{\file}[1]{\texttt{#1}}

\title[The best order of a sequential jury]{The ascending-descending order of a sequential jury\\ is not always the best one}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{91B12, 91B14, 60C05}
\keywords{sequential voting, jury theorem, voting order, herding, reliability of a verdict}

\begin{document}

\begin{abstract}
Alpern and Chen (2022) study juries of odd size $n$ that vote one after the other in public on two alternatives. Every juror
has an ability in $[0,1]$ and a private signal, and votes for the alternative that is more likely given this signal and the
earlier votes. For three jurors they proved that the majority is most often right if the juror of median ability votes first,
then the ablest one, then the weakest one. For every odd $n$ and distinct abilities they conjectured that the
ascending-descending order is best: first the $(n+1)/2$ ablest jurors in increasing order, then the others in decreasing order.
We show that this is false for every odd $n\ge5$. For five jurors with the abilities $1/5,1/4,3/10,7/20,2/5$ the verdict becomes
more reliable if the median juror and the next weaker one change places. For $n\ge7$ it is enough that the $(n+1)/2$ ablest
jurors have small and nearly equal abilities and the others much smaller ones; then the two ablest jurors should change
places. The proofs use a recursion for the margin between the alternatives, which becomes a simple random walk for small
abilities. The loss is small: in a numerical search it was at most $0.0003$ for five and $0.0011$ for seven jurors.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The model}

A jury has to decide between two alternatives $A$ and $B$. One of them is right, and each is right with probability $\frac12$.
The jury has an odd number $n$ of members. Each of them has an \emph{ability} $a\in[0,1]$, which is known to all, and receives
a private signal $s\in[-1,1]$. The signal has the density $(1+as)/2$ if $A$ is right and $(1-as)/2$ if $B$ is right. Given the
right alternative, the signals are independent. The jurors vote one after the other in public. Everybody votes for the
alternative that is more likely to be right, given the own signal and all earlier votes. The verdict is the majority of the
votes. The \emph{reliability} of a voting order is the probability that the verdict is right. This is the model of Alpern and
Chen \cite{AC}. They call this way of voting honest, since the jurors do not think about the effect of their votes on the
verdict. The question who should speak first in such a group goes back at least to Ottaviani and S{\o}rensen \cite{OS}.

For example, let three jurors of abilities $\frac12$, $\frac34$, $\frac14$ vote in this order. The first one votes for $A$ if
the signal is positive, and is right with probability $\frac12+\frac18=\frac58$. Suppose that the first vote is for $A$. Now $A$ is
right with probability $\frac58$, and the second juror votes for $B$ only if the signal is below $-\frac13$. If this happens, then
$A$ is right with probability $\frac5{14}$ only. The third juror has too little ability to compensate this and votes for $B$ for
every signal. This is called \emph{herding}. So the verdict is always the vote of the second juror. The reliability is
$\frac{17}{24}\approx0.7083$. The orders $(\frac34,\frac12,\frac14)$, $(\frac14,\frac34,\frac12)$, $(\frac34,\frac14,\frac12)$,
$(\frac14,\frac12,\frac34)$, $(\frac12,\frac14,\frac34)$ have the reliabilities $0.6985$, $0.6984$, $0.6875$, $0.6698$,
$0.6250$.

\subsection{The conjecture}

Alpern and Chen proved that for three jurors of different positive abilities the only best order is the one of the example: the juror of
median ability votes first, then the ablest one, then the weakest one \cite[Theorem 2]{AC}. They also proved that for every odd $n$
there is a best order in which the last two jurors vote in decreasing order of ability \cite[Theorem 1]{AC}. For
$n=2h+1$ jurors with abilities $a_1<a_2<\dots<a_n$ they define the \emph{ascending-descending order}
\[
  (a_{h+1},a_{h+2},\dots,a_n,\;a_h,a_{h-1},\dots,a_1).
\]
For $n=3$ this is the order above.

\begin{conjecture}[Alpern and Chen {\cite[Conjecture 1]{AC}}]
For every odd $n$ and every set of $n$ distinct abilities no order is more reliable than the ascending-descending order.
\end{conjecture}

As evidence they simulated the $60$ orders of the abilities $0.1,0.3,0.5,0.7,0.9$ in which the last two jurors vote in decreasing
order. For $n=7$ they simulated $500$ random juries, each in the ascending-descending order and in one random order. They added
that this search for counterexamples was not exhaustive.

Two theses by coauthors of Alpern and Chen contain results on five jurors in other models. In the sealed card model the signals are cards drawn
from a deck and the abilities are numbers of cards \cite{ACLP}. There the ascending-descending order is not among the five orders with the highest average reliability for
decks of $12$ to $30$ cards \cite[Section 3.3]{Pan}, \cite[Section 4.6]{Lee}. If every juror knows
only the last vote and not the earlier ones, then in a simulation it was the best order for $44$ percent of random juries of five \cite[Section
5.3]{Pan}. We know of no earlier result that decides the conjecture for some $n\ge5$.

\subsection{Results}

\begin{theorem}\label{thm:five}
\begin{enumerate}
\item[(a)] For five jurors with the abilities $\frac15,\frac14,\frac3{10},\frac7{20},\frac25$ the order
$(\frac14,\frac7{20},\frac25,\frac3{10},\frac15)$ has the reliability $0.634609\dots$, and the ascending-descending order
$(\frac3{10},\frac7{20},\frac25,\frac14,\frac15)$ has the reliability $0.634534\dots$.
\item[(b)] Let $\varepsilon>0$ be small enough. For the abilities $4\varepsilon,5\varepsilon,6\varepsilon,7\varepsilon,8\varepsilon$
the order $(5\varepsilon,7\varepsilon,8\varepsilon,6\varepsilon,4\varepsilon)$ is more reliable than the ascending-descending order
$(6\varepsilon,7\varepsilon,8\varepsilon,5\varepsilon,4\varepsilon)$.
\end{enumerate}
\end{theorem}

The jury in (a) is the case $\varepsilon=\frac1{20}$ of (b). In the better order the median juror and the next weaker one have changed
places. So it is not always best that the juror of median ability votes first.

\begin{theorem}\label{thm:seven}
Let $n=2h+1\ge7$. There is a nonempty open set of vectors of $n$ distinct abilities for which the ascending-descending order becomes more
reliable if the two ablest jurors change places.
\end{theorem}

Hence the conjecture is true for $n=3$ and false for every odd $n\ge5$. The reliability is a continuous function of positive
abilities, so the order in Theorem~\ref{thm:five} is better for an open set of juries too.

Part (a) is a computation with fractions, see Table~\ref{tab:exact}. Part (b) and Theorem~\ref{thm:seven} have proofs that can be checked by hand. We do
not want to discourage the use of the ascending-descending order. In all our examples it loses very little, see
Section~\ref{sec:search}.

The first version of this paper was made public on 25 December 2026. Two days later a preprint of He \cite{He} appeared, which also refutes
the conjecture, with a jury of seven in which the first and the fifth juror of the ascending-descending order change places.
A manuscript of Du \cite{Du}, first released on 28 December 2026, refutes it with another jury of five and goes further: it states that two orders are enough
for all juries of five, and eight orders for all juries of seven.

\section{The margin}\label{sec:margin}

After some votes let $A$ be right with probability $\theta$. The \emph{margin} is $m=\theta-(1-\theta)=2\theta-1$. It is
positive if $A$ is more likely, and $0$ at the beginning.

\begin{lemma}\label{lem:margin}
Let $m$ be the margin before the vote of a juror of ability $a>0$.
\begin{enumerate}
\item[(a)] If $|m|<a$, then the juror votes for $A$ with probability $\dfrac{(a+m)(2+am-m^2)}{4a}$, and then the margin is
$\dfrac{m+a}{2+am-m^2}$. The juror votes for $B$ with probability $\dfrac{(a-m)(2-am-m^2)}{4a}$, and then the margin is
$\dfrac{m-a}{2-am-m^2}$.
\item[(b)] If $|m|\ge a$, then the juror votes for $A$ if $m>0$ and for $B$ if $m<0$, and the margin does not change.
\end{enumerate}
\end{lemma}

\begin{proof}
With the signal $s$ the juror votes for $A$ if $(1+m)(1+as)\ge(1-m)(1-as)$, which means $as\ge-m$. If $|m|\ge a$, this holds for all $s$ or for
no $s$, apart from an event of probability $0$, and the vote gives no information. Let $|m|<a$ and $t=-m/a$. The probability of a vote for $A$ is
\[
  \int_t^1\frac{1+as}2\,ds=\frac{(a+m)(2+a-m)}{4a}\ \text{ if $A$ is right,}\qquad
  \int_t^1\frac{1-as}2\,ds=\frac{(a+m)(2-a+m)}{4a}\ \text{ if $B$ is right.}
\]
We multiply these numbers by $(1+m)/2$ and $(1-m)/2$. The sum of the products is $(a+m)(2+am-m^2)/(4a)$, the difference is $(a+m)^2/(4a)$, and the new margin is
the difference divided by the sum. A vote for $B$ is the same with $-m$ in place of $m$.
\end{proof}

\begin{lemma}\label{lem:reliability}
Let $M$ be the margin at the moment when one alternative gets its $(h+1)$st vote. Then the reliability is $\frac12(1+\EE|M|)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:margin} the margin after a vote is positive if the vote was for $A$ and negative if it was for $B$. The last vote before the decision is for
the winning alternative. So the verdict is the alternative that is more likely to be right, and it is right with probability $(1+|M|)/2$.
\end{proof}

\section{Small abilities}\label{sec:small}

Let the abilities in voting order be $\varepsilon b_1,\varepsilon b_2,\dots$ with fixed positive numbers $b_i$ and a small $\varepsilon$. We write the margin
after $i$ votes as $\frac\varepsilon2L_i$. In the limit $\varepsilon\to0$ Lemma~\ref{lem:margin} turns into the following rule for a random walk. It starts at $L_0=0$. If
$|L_{i-1}|<2b_i$, then
\begin{equation}\label{eq:walk}
\begin{aligned}
  L_i&=\tfrac12L_{i-1}+b_i\ \text{ with probability }\ \frac{|L_i|}{2b_i}\quad\text{(vote for $A$)},\\
  L_i&=\tfrac12L_{i-1}-b_i\ \text{ with probability }\ \frac{|L_i|}{2b_i}\quad\text{(vote for $B$)}.
\end{aligned}
\end{equation}
If $|L_{i-1}|\ge2b_i$, then $L_i=L_{i-1}$, and the vote follows the sign of $L_{i-1}$. Let $W(b_1,\dots,b_n)$ be the mean of $|L|$ at the moment when one alternative gets its $(h+1)$st vote.

\begin{lemma}\label{lem:limit}
For $\varepsilon\to0$ the reliability of the order $(\varepsilon b_1,\dots,\varepsilon b_n)$ is $\frac12+\frac\varepsilon4W(b_1,\dots,b_n)+O(\varepsilon^3)$.
\end{lemma}

\begin{proof}
Put $a=\varepsilon b$ and $m=\frac\varepsilon2L$ in Lemma~\ref{lem:margin}(a). The terms $am$ and $m^2$ are of the order $\varepsilon^2$, so the probabilities and the values of $2m/\varepsilon$ differ from
those in \eqref{eq:walk} by $O(\varepsilon^2)$. If $|L_{i-1}|=2b_i$, then the first rule gives $L_i=L_{i-1}$ with probability $1$, as the second one does. So the rules fit together at the boundary between them, the mean of $|L|$ at the decision is a
Lipschitz continuous function of the value at every step, and the errors remain $O(\varepsilon^2)$ after $n$ steps. Now apply Lemma~\ref{lem:reliability}.
\end{proof}

\begin{lemma}\label{lem:closed}
Suppose that $k$ jurors vote according to \eqref{eq:walk} and nobody follows, that is, $|L_{i-1}|<2b_i$ for all $i\le k$ in all cases. Then
\[
  \EE|L_k|=b_k+\frac1{4b_k}\sum_{i=1}^{k-1}\Bigl(\frac34\Bigr)^{k-1-i}b_i^2 .
\]
\end{lemma}

\begin{proof}
Let $L=L_{i-1}$ and $b=b_i$. Given $L$, the mean of $|L_i|$ is $\frac1{2b}\bigl((b+\frac L2)^2+(b-\frac L2)^2\bigr)=b+\frac{L^2}{4b}$, and the mean of $L_i^2$ is
$\frac1{2b}\bigl((b+\frac L2)^3+(b-\frac L2)^3\bigr)=b^2+\frac34L^2$. The second formula and $L_0=0$ give $\EE L_{k-1}^2=\sum_{i=1}^{k-1}(\frac34)^{k-1-i}b_i^2$. Insert this in the first one for $i=k$.
\end{proof}

\section{Five jurors}\label{sec:five}

\begin{proof}[Proof of Theorem~\ref{thm:five}\textup{(b)}]
By Lemma~\ref{lem:limit} it is enough to show that $W(5,7,8,6,4)>W(6,7,8,5,4)$. By symmetry we may assume that the first vote is for $A$. Table~\ref{tab:walk} lists all records up to the
decision. In each row the values of $L$ follow from \eqref{eq:walk}: halve the last value and add or subtract the next number $b$. The probability $p$ of a record, given that the first vote is for $A$, is the product of the numbers $|L_i|/(2b_i)$
for $i\ge2$, and a juror who follows contributes no factor. In the order $(6,7,8,5,4)$ the fourth juror follows after the votes $ABB$, because $|{-10}|=2\cdot5$. Adding the products $p\,|L|$ we get
\[
  W(6,7,8,5,4)=\frac{311071}{28672}=10.8492\dots,\qquad W(5,7,8,6,4)=\frac{273408343}{25165824}=10.8642\dots. \qedhere
\]
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l@{\quad}llr@{\qquad}llr@{}}
\toprule
& \multicolumn{3}{c}{order $(6,7,8,5,4)$} & \multicolumn{3}{c}{order $(5,7,8,6,4)$}\\
\cmidrule(r{1.6em}){2-4}\cmidrule{5-7}
votes & $L_1,L_2,\dots$ & $p$ & $p\,|L|$ & $L_1,L_2,\dots$ & $p$ & $p\,|L|$\\
\midrule
$AAA$ & $6,10,13$ & $0.580357$ & $7.544643$ & $5,\frac{19}2,\frac{51}4$ & $0.540737$ & $6.894392$\\
$AABA$ & $6,10,-3,\frac72$ & $0.046875$ & $0.164063$ & $5,\frac{19}2,-\frac{13}4,\frac{35}8$ & $0.050252$ & $0.219854$\\
$AABBA$ & $6,10,-3,-\frac{13}2,\frac34$ & $0.008161$ & $0.006121$ & $5,\frac{19}2,-\frac{13}4,-\frac{61}8,\frac3{16}$ & $0.002053$ & $0.000385$\\
$AABBB$ & $6,10,-3,-\frac{13}2,-\frac{29}4$ & $0.078892$ & $0.571969$ & $5,\frac{19}2,-\frac{13}4,-\frac{61}8,-\frac{125}{16}$ & $0.085530$ & $0.668202$\\
$ABAA$ & $6,-4,6,8$ & $0.085714$ & $0.685714$ & $5,-\frac92,\frac{23}4,\frac{71}8$ & $0.085432$ & $0.758207$\\
$ABABA$ & $6,-4,6,-2,3$ & $0.008036$ & $0.024107$ & $5,-\frac92,\frac{23}4,-\frac{25}8,\frac{39}{16}$ & $0.009165$ & $0.022341$\\
$ABABB$ & $6,-4,6,-2,-5$ & $0.013393$ & $0.066964$ & $5,-\frac92,\frac{23}4,-\frac{25}8,-\frac{89}{16}$ & $0.020916$ & $0.116346$\\
$ABBAA$ & does not occur & & & $5,-\frac92,-\frac{41}4,\frac78,\frac{71}{16}$ & $0.008328$ & $0.036957$\\
$ABBAB$ & does not occur & & & $5,-\frac92,-\frac{41}4,\frac78,-\frac{57}{16}$ & $0.006686$ & $0.023820$\\
$ABBB$ & $6,-4,-10,-10$ & $0.178571$ & $1.785714$ & $5,-\frac92,-\frac{41}4,-\frac{89}8$ & $0.190900$ & $2.123768$\\
\midrule
sum & & $1$ & $10.849295$ & & $1$ & $10.864271$\\
\bottomrule
\end{tabular}
\caption{The random walk for small abilities in the ratio $4:5:6:7:8$. The last value in each row is the value at the decision. All numbers are rounded.}
\label{tab:walk}
\end{table}

For Theorem~\ref{thm:five}(a) one uses the exact rule of Lemma~\ref{lem:margin} in the same way. Table~\ref{tab:exact} has the result. The products $p\,|M|$ add up to $0.134535$ for the ascending-descending order and to $0.134610$ for the other one. The
other half of the records, which begin with $B$, gives the same sums. So by Lemma~\ref{lem:reliability} the reliabilities are $0.634535$ and $0.634610$. The rounding errors are much smaller than the difference, and the program \file{verify.py} computes
the two reliabilities as fractions (they are in the file \file{data.json}). According to this program, the better order in Theorem~\ref{thm:five}(a) is the best of all $120$ orders, and the ascending-descending order is the second best.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l@{\qquad}ccc@{\qquad\quad}ccc@{}}
\toprule
& \multicolumn{3}{c}{order $(\frac3{10},\frac7{20},\frac25,\frac14,\frac15)$} & \multicolumn{3}{c}{order $(\frac14,\frac7{20},\frac25,\frac3{10},\frac15)$}\\
\cmidrule(r{2.4em}){2-4}\cmidrule{5-7}
votes & $p$ & $|M|$ & $p\,|M|$ & $p$ & $|M|$ & $p\,|M|$\\
\midrule
$AAA$ & $0.298400$ & $0.317150$ & $0.094638$ & $0.278049$ & $0.311064$ & $0.086491$\\
$AABA$ & $0.021049$ & $0.084429$ & $0.001777$ & $0.022749$ & $0.107094$ & $0.002436$\\
$AABBA$ & $0.003591$ & $0.017739$ & $0.000064$ & $0.000733$ & $0.003661$ & $0.000003$\\
$AABBB$ & $0.039460$ & $0.182278$ & $0.007193$ & $0.042526$ & $0.196344$ & $0.008350$\\
$ABAA$ & $0.040147$ & $0.199530$ & $0.008010$ & $0.040414$ & $0.220722$ & $0.008920$\\
$ABABA$ & $0.003496$ & $0.075212$ & $0.000263$ & $0.003966$ & $0.060981$ & $0.000242$\\
$ABABB$ & $0.005918$ & $0.124793$ & $0.000739$ & $0.009335$ & $0.139030$ & $0.001298$\\
$ABBAA$ & $0.000155$ & $0.100488$ & $0.000016$ & $0.004124$ & $0.112181$ & $0.000463$\\
$ABBAB$ & $0.000153$ & $0.099512$ & $0.000015$ & $0.003196$ & $0.087820$ & $0.000281$\\
$ABBB$ & $0.087631$ & $0.249008$ & $0.021821$ & $0.094908$ & $0.275282$ & $0.026127$\\
\midrule
sum & $0.5$ & & $0.134535$ & $0.5$ & & $0.134610$\\
\bottomrule
\end{tabular}
\caption{Theorem~\ref{thm:five}(a). The probabilities $p$ of the records that begin with $A$, and the margins $|M|$ at the decision, rounded.}
\label{tab:exact}
\end{table}

\section{Seven or more jurors}\label{sec:seven}

\begin{proof}[Proof of Theorem~\ref{thm:seven}]
Let $k=h+1\ge4$. We choose numbers $b_1<b_2<\dots<b_k=1$ with $b_1>1-2^{-k}$. Let the $k$ ablest jurors have the abilities $\varepsilon b_1,\dots,\varepsilon b_k$, and let the $h$ other ones be so
weak that they always follow if they vote after the $k$ ablest. We shall see that this is possible. We compare the ascending-descending order with the order in which the two ablest jurors have changed places. In both orders the $k$ ablest jurors vote first.

Consider the walk \eqref{eq:walk} for these $k$ jurors. We have $|L_i|\le1+\frac12+\dots+2^{1-i}=2-2^{1-i}$, and for $i\le k-1$ this is less than $2b_1$. So
nobody follows among the $k$ ablest jurors, and all values $L_1,\dots,L_k$ are different from $0$. For small $\varepsilon$ the same is true for the margins. Now let the weak jurors have distinct positive abilities that are smaller than the absolute values of all
possible margins after $k$ votes. Then they follow, and the margin stays as it is. The alternative favored by the margin has the vote of the $k$th juror and gets the votes of the $h=k-1$ weak jurors, as far as they are needed. So it
wins. By Lemma~\ref{lem:reliability}, and as in the proof of Lemma~\ref{lem:limit}, the reliability is $\frac12+\frac\varepsilon4\EE|L_k|+O(\varepsilon^3)$.

Let $x=b_{k-1}$, $y=b_k$ and $Q=\sum_{i=1}^{k-2}(\frac34)^{k-1-i}b_i^2$. By Lemma~\ref{lem:closed}, $\EE|L_k|$ is $y+\frac{x^2+Q}{4y}$ for the ascending-descending order and $x+\frac{y^2+Q}{4x}$ for the other one. The second number minus the first one is
\begin{equation}\label{eq:gain}
  (y-x)\Bigl(\frac{x^2+xy+y^2+Q}{4xy}-1\Bigr).
\end{equation}
If all $b_i$ tend to $1$, then $Q$ tends to $\sum_{i=1}^{k-2}(\frac34)^i=3-4(\frac34)^{k-1}$, and the second factor tends to
\[
  \frac{6-4(\frac34)^{k-1}}4-1=\frac12-\Bigl(\frac34\Bigr)^{k-1}\ge\frac12-\frac{27}{64}>0 .
\]
So \eqref{eq:gain} is positive if the $b_i$ are close enough to $1$, and then the exchange makes the order more reliable for small $\varepsilon$. By continuity this holds for an open set of ability vectors.
\end{proof}

The reason is easy to state. Up to the common factor $\frac\varepsilon4$, a small gain in the ability of the last of $k$ equally able jurors is worth $(\frac34)^{k-1}$, and for the juror before it is worth $\frac12$. For $k=3$ the first number is larger, for $k\ge4$ the second
one. An example for $n=7$ are the abilities $0.001$, $0.002$, $0.003$, $0.30$, $0.31$, $0.32$, $0.33$. The exchange of the two ablest jurors increases the reliability from $0.624503\dots$ to $0.624535\dots$.

\subsection*{Nearly equal abilities}

One can also ask what happens if all $n$ abilities are small and nearly equal. Let $D_i$ be the derivative of $W$ with respect to $b_i$ at $b=(1,\dots,1)$. It exists, because
$|L_i|<2$ in the walk with $b=(1,\dots,1)$. Let the abilities be $\varepsilon(1+\delta x_i)$ with distinct $x_i$. If $\delta$ is small, and $\varepsilon$ is small enough depending on $\delta$, then the best order puts the ablest juror at the position with the largest
derivative, the next one at the position with the second largest derivative, and so on. Table~\ref{tab:equal} shows the derivatives. For $n=5$ we get the ascending-descending order again. For $n=7$, $9$ and $11$ the position right after the
middle one is more important than the first one, and the ascending-descending order is not optimal for these juries.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rll@{}}
\toprule
$n$ & derivatives $D_1,\dots,D_n$ & positions from the ablest juror to the weakest\\
\midrule
$3$ & $0.453,0.703,0.234$ & $2,1,3$\\
$5$ & $0.263,0.422,0.596,0.240,0.091$ & $3,2,1,4,5$\\
$7$ & $0.163,0.262,0.404,0.543,0.228,0.109,0.041$ & $4,3,2,5,1,6,7$\\
$9$ & $0.104,0.165,0.260,0.393,0.515,0.215,0.111,0.055,0.020$ & $5,4,3,6,2,7,1,8,9$\\
$11$ & $0.066,0.105,0.167,0.259,0.386,0.499,0.205,0.109,0.060,0.030,0.010$ & $6,5,4,7,3,8,2,1,9,10,11$\\
\bottomrule
\end{tabular}
\caption{The best order for small and nearly equal abilities. The derivatives were computed as fractions and are rounded here.}
\label{tab:equal}
\end{table}

\section{How often and how much}\label{sec:search}

The numbers in this section come from numerical searches in floating point, unless something else is said. They are observations and not theorems.

For random juries with independent abilities, uniform in $[0,1]$, we compared the ascending-descending order with other orders. Table~\ref{tab:search} shows how often it is not optimal, and the largest difference to a better order that a local search over the abilities found.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrlll@{}}
\toprule
$n$ & random juries & compared with & not optimal & largest difference found\\
\midrule
$5$ & $1{,}000{,}000$ & all orders & $0.17$ percent & $0.00026$\\
$7$ & $18{,}000$ & all orders & $5.5$ percent & $0.00103$\\
$9$ & $20{,}000$ & repeated exchanges of two jurors & at least $13.9$ percent & $0.0019$\\
\bottomrule
\end{tabular}
\caption{Results of the numerical search.}
\label{tab:search}
\end{table}

The largest differences occurred near the abilities $0.183,0.234,0.292,0.292,0.398$ for $n=5$, and near $0.244,0.244,0.315,0.457,0.457,0.457,0.570$ for $n=7$. For five jurors the loss was never more than $0.03$ percentage points. This may
explain why the simulations in \cite{AC} did not show the effect.

Simple examples are rare for $n=5$. The ascending-descending order is optimal for all sets of five distinct multiples of $\frac1{15}$ in $(0,1]$, and for all sets of five distinct multiples of $\frac1{16}$ except $\frac4{16},\frac5{16},\frac6{16},\frac7{16},\frac8{16}$. For $n\ge7$ they are easy to
find. Take the abilities $\frac1{20},\frac2{20},\dots,\frac n{20}$. In units of $\frac1{20}$, the order $(3,5,6,7,4,2,1)$ has the reliability $0.617412$ and the ascending-descending order $0.617282$. For $n=9$ the
order $(4,6,7,8,9,5,3,2,1)$ has $0.659793$ against $0.659494$, and for $n=11$ the order $(5,6,8,9,10,11,7,4,3,2,1)$ has $0.703322$ against $0.702862$. These six values were computed as fractions.

A weaker conjecture would be that some order that first increases and then decreases is always optimal. For $n=7$ this is false too. For the abilities $19,20,21,22,39,40,49$ in units of $\frac1{50}$ the order $(22,39,40,49,20,21,19)$ is better than all $64$ orders of
this shape. The difference is only $6\cdot10^{-6}$; it was checked with fractions.

Our exact values for the nine orders in Table~2 of \cite{AC} agree with the simulated ones to within $0.1$ percentage points. For the increasing order of the same abilities we get $0.7039$, while \cite{AC} reports $71.5$ percent.

\section{Programs}

Two programs accompany this paper. They are written in Python, need no other packages, share no code, and run for less than a minute. They compute with fractions, except where many orders are compared. The program \file{verify.py} integrates the densities of the model directly. It
reproduces the formula and the theorem of \cite{AC} for three jurors, computes the reliabilities of all $120$ orders for Theorem~\ref{thm:five}(a) and the numbers in Tables~\ref{tab:walk} and~\ref{tab:exact}, and checks the examples in Sections~\ref{sec:seven} and~\ref{sec:search}. The program
\file{second\_check.py} uses the distribution functions and the rule for the thresholds that are printed in \cite{AC}, sums over all $2^n$ voting records, and gets the same values. It also checks Lemmas~\ref{lem:margin}, \ref{lem:reliability} and~\ref{lem:closed}, the inequality at the end of the proof of
Theorem~\ref{thm:seven}, and Table~\ref{tab:equal}. The programs for the random juries and for the search of the largest differences are not included.

\section{Open questions}

For five jurors of abilities $a_1<\dots<a_5$, is one of the two orders $(a_3,a_4,a_5,a_2,a_1)$ and $(a_2,a_4,a_5,a_3,a_1)$ always optimal? This was the case for all $1{,}000{,}000$ random juries. Is there for every odd $n$ an optimal order in which the weakest juror votes
last? We found no exception. How large can the difference between the best order and the ascending-descending order become when $n$ grows?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}